\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage[expansion=false]{microtype}
\usepackage[title]{appendix}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\pdftrailerid{}

\hypersetup{
  pdfauthor={Peter Graham},
  pdftitle={A finitely presented non-hyperbolic group of cohomological dimension two without Baumslag--Solitar subgroups}
}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\BS}{\operatorname{BS}}
\newcommand{\cd}{\operatorname{cd}}

\title{A finitely presented non-hyperbolic group of cohomological dimension two without Baumslag--Solitar subgroups}
\author{Peter Graham\\ \small\url{https://orcid.org/0009-0007-8493-1505}}
\date{December 23, 2026}

\begin{document}
\maketitle

\begin{abstract}
We construct a finitely presented group of integral cohomological dimension two that is not hyperbolic and contains no Baumslag--Solitar subgroup $\BS(p,q)$ with $p$ and $q$ nonzero. This answers a question recorded as open by Marco Linton and Carl-Fredrik Nyberg-Brodda. The group is a subgroup of a hyperbolic group. The construction modifies a cube complex of Robert Kropholler by restricting its defining graphs with binary labels. This makes all ascending and descending links simply connected and acyclic and bounds the shorter side of every flat rectangle, and a count of cubes gives a level whose quotient has Euler characteristic greater than one. The main theorem is proved in Lean on the assumption of four published theorems.

This work has not yet been reviewed by experts. The proofs, Lean formalization and text were produced by AI models from OpenAI, Anthropic and Google, working under the author's direction.
\end{abstract}

\section{Introduction}

A finitely presented group of cohomological dimension two can fail to be hyperbolic without containing a Baumslag--Solitar group
\[
  \BS(p,q)=\langle x,t\mid t x^p t^{-1}=x^q\rangle ,\qquad p,q\neq 0,
\]
even if it is a subgroup of a hyperbolic group. This answers a question in the survey of Linton and Nyberg-Brodda \cite[Section~2.6.1]{lnb}, who write: ``It is still open as to whether there exist finitely presented groups of cohomological dimension two without Baumslag--Solitar subgroups that are not hyperbolic.''

As in that survey, a group is hyperbolic if it acts geometrically, that is, properly and cocompactly by isometries, on a proper geodesic hyperbolic metric space. We write $\cd G$ for the cohomological dimension of a group $G$ over $\Z$.

\begin{theorem}\label{thm:main}
There is a finitely presented group $G$ of cohomological dimension two that contains no subgroup isomorphic to $\BS(p,q)$ for any nonzero integers $p,q$, and that is not hyperbolic. Moreover, $G$ is isomorphic to a subgroup of a hyperbolic group.

The proof uses four published theorems: Theorem~\ref{thm:cat} (Cartan--Hadamard and Gromov), Theorem~\ref{thm:flat} (Genevois), Theorem~\ref{thm:hyp} (on torsion-free hyperbolic groups) and Theorem~\ref{thm:ext} (Dahmani, Krishna M~S and Mutanguha).
\end{theorem}

The theorem is proved in Lean on the assumption of these four theorems; see Section~\ref{sec:formal}.

Without the restriction on dimension, the question was first answered by Brady \cite[Theorem~1.1]{brady} (see \cite[Question~1.1]{bestvina}). The example is a finitely presented subgroup of a torsion-free hyperbolic group, where the ambient group has cohomological dimension three. Italiano, Martelli and Migliorini \cite[Corollary~3]{imm} gave an example with a finite classifying space, of cohomological dimension four. In dimension two, Rips gave finitely generated examples that are not finitely presented (see \cite[Section~1]{brady} and \cite[Section~1]{bkv}). Martelli \cite[Theorem~2]{martelli} gave a compact non-positively curved (locally CAT(0)) space of dimension four whose fundamental group is not hyperbolic and contains no $\Z^2$. Gardam, Kielak and Logan \cite[Questions~1.1 and~1.2]{gkl} discuss two versions of the question for groups with a finite classifying space of dimension at most three, and note that they are open in cohomological dimension two.

Extending work of Lodha \cite{lodha}, Kropholler \cite[Section~4]{kropholler} built finite cube complexes whose fundamental groups are hyperbolic and have finitely presented subgroups that are not hyperbolic. We modify that construction.

Gersten \cite[Theorem~5.4]{gersten} proved that if a hyperbolic group has cohomological dimension two, then all its finitely presented subgroups are hyperbolic (see \cite[Corollary~1.2]{amp}). By Theorem~\ref{thm:main}, it is not enough that the subgroup has cohomological dimension two.

Two related questions are not settled here. Gersten asked whether one-relator groups without Baumslag--Solitar subgroups are hyperbolic (see \cite[Section~1]{gkl}); two recent preprints claim that they are \cite{km,openai}. Bestvina \cite[Question~1.1]{bestvina} recorded the question as open for fundamental groups of non-positively curved 2-complexes.

\section{Idea of the proof}

Kropholler builds a finite three-dimensional cube complex from three bipartite graphs, with a map to the circle. We restrict the edges of the ambient graphs by binary labels, which make every ascending and descending link (the links of outgoing and of incoming edges) simply connected with the homology of a point. On the universal cover the map lifts to a height function. The kernel $G$ of the induced map from the fundamental group to $\Z$ acts freely and cocompactly on its level sets, which are two-dimensional and have the same two properties. This gives finite presentability and cohomological dimension at most two.

A count of cubes shows that some level has a quotient by $G$ with Euler characteristic greater than one. If $G$ were hyperbolic, it would be virtually a free product of surface groups and free groups by Theorem~\ref{thm:ext}, and its Euler characteristic would be too small. The ambient group is torsion-free, and it is hyperbolic because the shorter sides of the flat rectangles in its complex are bounded. So $G$ contains no Baumslag--Solitar subgroup, by Theorem~\ref{thm:hyp}.

\section{Background}\label{sec:cited}

A \emph{cube complex} here has dimension at most three. Each edge has an orientation and one of three colors, indexed by $\Z/3$. The edges of a cube at a common vertex have distinct colors, and opposite edges of a square agree in color and orientation. A \emph{height function} is an integer function on the vertices that increases by one along each edge. A \emph{flat rectangle} in $Y$ is a map to $Y$ of the vertices of $[0,a]\times[0,b]$, with $a,b\ge 1$, that sends unit squares to squares and preserves distances in the edge graphs.

\begin{theorem}[Cartan--Hadamard and Gromov]\label{thm:cat}
A nonempty, connected and simply connected cube complex with a height function whose vertex links are flag simplicial complexes has the integral homology of a point.
\end{theorem}

Such a complex is CAT(0), and hence contractible, by \cite[I.7.50, II.1.5, II.4.1 and~II.5.20]{bh}; see also \cite[Section~2]{vijayan}.

\begin{theorem}[{Genevois \cite[Theorem~3.3, (ii)$\Rightarrow$(i)]{genevois}}]\label{thm:flat}
Let $Y$ be as in Theorem~\ref{thm:cat}. If there is an $L$ with $\min(a,b)\le L$ for every flat rectangle $[0,a]\times[0,b]$ in $Y$, then the edge graph of $Y$ is hyperbolic.
\end{theorem}

Here $Y$ is CAT(0), as above.

\begin{theorem}[{see Gardam, Kielak and Logan \cite[Section~1]{gkl}}]\label{thm:hyp}
A torsion-free hyperbolic group contains no subgroup isomorphic to $\Z^2$. If $x\ne1$ is an element of it and $x^m$ is conjugate to $x^n$, then $|m|=|n|$.
\end{theorem}

This follows from \cite[Corollary~III.$\Gamma$.3.10]{bh} and its proof.

\begin{theorem}[{Dahmani, Krishna M~S and Mutanguha \cite[Proposition~5.2]{dkm}}]\label{thm:ext}
If $G$ is a hyperbolic group and some extension $G\rtimes\Z$ does not contain a copy of $\Z^2$, then $G$ has a characteristic finite-index subgroup that is a free product of closed surface groups and free groups.
\end{theorem}

\section{The label graph}

Fix an odd integer $n>2^{64}$, for instance $n=2^{65}+1$. A \emph{label} is an element $(a,b,r,u)$ of $\{0,1\}^3\times\Z/n$, with first, second and third bits $a,b,r$. Take two disjoint copies of the set of labels, left and right, and write $\bar a=1-a$. Let $\Gamma$ be the bipartite graph in which a left label $(a,b,r,u)$ is joined to the following right labels for each $s\in\{0,1\}$, where $h_t=2^{4j+t}$ and $j=8a+4b+2r+s$:
\[
  (a,\bar b,s,u+h_0),\qquad (\bar a,b,s,u+h_1),\qquad (\bar a,\bar b,s,u+h_2)\ \text{if }u\neq0,\qquad (\bar a,\bar b,s,u+h_3).
\]

\begin{lemma}\label{lem:labels}
\begin{enumerate}
\item[\textup{(a)}] $\Gamma$ contains no four-cycle.
\item[\textup{(b)}] For each label on either side and each $s\in\{0,1\}$, exactly one neighbor in $\Gamma$ has third bit $s$ and the same first bit. The same holds for the second bit.
\item[\textup{(c)}] Fix bits $\beta,r,\gamma,s$. The graph induced by $\Gamma$ on the left labels with second bit $\beta$ and third bit $r$ and the right labels with first bit $\gamma$ and third bit $s$ is a tree. So is the graph induced on the left labels with first bit $\beta$ and third bit $r$ and the right labels with second bit $\gamma$ and third bit $s$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) In a four-cycle, the shifts of two opposite edges and those of the other two have the same sum modulo $n$, and as integers since each sum is at most $2^{64}$. Binary expansions determine the unordered pair of shifts, including when a shift is repeated. Hence two consecutive edges of the cycle have the same shift. A shift $h_t=2^{4j+t}$ determines $j$ and $t$, and so all bits of both ends, so these edges coincide, as they share a vertex.

(b) The first bit agrees only for the shift $h_0$, and the second only for $h_1$. For fixed bits each of these is a perfect matching.

(c) In the first graph, consider the left labels with first bit $\bar\gamma$ and the right labels with second bit $\bar\beta$. They are joined by the shifts $h_2$ and $h_3$ with the same $j$. Since $h_3-h_2=h_2$ is a unit modulo $n$, all edges with these two shifts would form one cycle of length $2n$. Exactly one is omitted, at $u=0$, which leaves a spanning path. The remaining left labels are attached to this path by $h_0$ and the right ones by $h_1$. There are no other edges, so these are leaves. The second graph is similar, with $h_0$ and $h_1$ exchanged.
\end{proof}

\section{The cube complex}

Let $T$ be the directed graph on the left and right labels with an edge from left $(a,b,r,u)$ to right $(c,d,s,v)$ if $r=s$ and $a=c$, and an edge from right $(c,d,s,v)$ to left $(a,b,r,u)$ if $r\ne s$ and $b=d$. In the product of three copies of $T$, indexed by $\Z/3$, keep a vertex $(z_0,z_1,z_2)$ if $z_i$ and $z_{i+1}$ are adjacent in $\Gamma$ whenever $z_i$ is a left label and $z_{i+1}$ a right label. Let $X$ be the full subcomplex on the vertices kept. The color of an edge is the coordinate that changes, and the orientation comes from $T$. The \emph{ascending} link of a vertex is the part of its link spanned by outgoing edges, and the \emph{descending} link is the part spanned by incoming ones.

\begin{lemma}\label{lem:links}
Let $Y$ be a cube complex with a height function and a covering map to $X$.
\begin{enumerate}
\item[\textup{(a)}] The vertex links of $Y$ are flag simplicial complexes.
\item[\textup{(b)}] Every ascending link and every descending link in $Y$ is simply connected and has the integral homology of a point.
\end{enumerate}
\end{lemma}

\begin{proof}
Links are preserved by coverings, so we work in $X$. A cube of the product lies in $X$ when its vertices do, and each condition on a vertex involves two coordinates. Hence directions of distinct colors span a cube exactly when they do so pairwise, which gives (a).

For (b), let all $z_i$ be left labels. Changing $z_i$ gives a right label $w$ adjacent to $z_{i-1}$ in $\Gamma$ and to $z_i$ in $T$. Changes in different coordinates are compatible, so the link is a join of three discrete sets. In the ascending link, $w$ has the third and first bits of $z_i$. By Lemma~\ref{lem:labels}(b) there is exactly one such $w$ if $z_{i-1}$ and $z_i$ have the same first bit. Some two cyclically consecutive labels have the same first bit, so one factor of the join is a point and the link is a cone. In the descending link, $w$ has the opposite third bit and the second bit of $z_i$, and the same argument applies to second bits. If all $z_i$ are right labels, a new left label is adjacent in $\Gamma$ to $z_{i+1}$ and in $T$ to $z_i$, and the argument is the same.

Otherwise there is a unique coordinate $k$ with $z_{k-1}$ left and $z_{k+1}$ right. We call color $k$ \emph{special} at this vertex. A new left label in coordinate $k+1$ need only be adjacent in $T$ to $z_{k+1}$, and a new right label in coordinate $k-1$ only to $z_{k-1}$. Changing both adds the condition that they are adjacent in $\Gamma$. A change in coordinate $k$ is compatible with all of these. Thus the link is the join of a discrete set, the special directions, with a graph $D$ induced by $\Gamma$. In the ascending link the left labels of $D$ are all labels with given second and third bits, and the right labels all those with given first and third bits. In the descending link, first and second are exchanged. By Lemma~\ref{lem:labels}(c) the graph is a tree, so the join is contractible.
\end{proof}

\section{Flat rectangles}

\begin{lemma}\label{lem:rect}
Let $Y$ be a cube complex with a height function and a covering map to $X$. Every flat rectangle $[0,a]\times[0,b]$ in $Y$ satisfies $\min(a,b)\le4$.
\end{lemma}

\begin{proof}
Recall from the proof of Lemma~\ref{lem:links} that color $m$ is special at a vertex if coordinate $m-1$ is left and $m+1$ is right. If the three sides are not all equal, exactly one color is special, and the link is the join of the special directions with a graph $D$ induced by $\Gamma$.

Suppose $a,b\ge5$. Opposite edges of a square have the same color and adjacent ones different colors, so horizontal and vertical edges use disjoint sets of colors. After exchanging the axes if necessary, all vertical edges have one color $k$. The coordinates $k-1$ and $k+1$ are then constant along each column. We record their sides by two letters, such as $LR$, in this order. Each horizontal step between two columns has one color and changes one letter. The side of coordinate $k$ alternates along a column, so both sides occur at interior vertices.

At an interior vertex whose three sides are not all equal, the four grid directions form a four-cycle in the link. Since $D$ contains no four-cycle by Lemma~\ref{lem:labels}(a), one of the four directions is special. The special color is $k-1$ at $LL$ when coordinate $k$ is right, and $k+1$ at $RR$ when it is left. At $RL$ it is $k-1$ when coordinate $k$ is right and $k+1$ when it is left. So at an interior column $LL$ one of the two horizontal steps has color $k-1$, at $RR$ one has color $k+1$, and at $RL$ one has color $k-1$ and the other $k+1$.

Among the $a\times b$ flat rectangles in $Y$ whose vertical edges have color $k$, choose one with the fewest interior columns $RL$. Suppose there is such a column. At each of its vertices, exactly one of the two horizontal directions is special, so they span a square, as the link is a join, and a cube with each vertical direction by Lemma~\ref{lem:links}(a). Replace each vertex of the column by the opposite vertex of this square. The cubes supply the edges and squares of the new column, and the corners of the rectangle do not move. Any two vertices of the grid lie on a monotone path joining opposite corners, which has the length of a geodesic, so the new map preserves distances. The new column is $LR$, contradicting minimality.

So no interior column is $RL$. Columns $1$ to $4$ are interior, since $a\ge5$. One of the columns $2$ and $3$ is $LL$ or $RR$, since the step between them changes one letter, and both its neighbors are interior. The required step, of color $k-1$ at $LL$ and $k+1$ at $RR$, leads to $RL$, a contradiction.
\end{proof}

\section{Levels}

Let $Y$ be a cube complex with a height function and let $t$ be an integer. The \emph{level} of $Y$ at $t$ is the set of points of height $t+\frac12$, where the height is extended affinely to cubes. It has one $(k-1)$-cell for every $k$-cube with vertices on both sides.

\begin{lemma}\label{lem:morse}
Let $Y$ be a nonempty, simply connected cube complex with a height function and with the integral homology of a point, such that all ascending and descending links are simply connected and have the integral homology of a point. Let a group $N$ act on $Y$, preserving colors, orientations and heights, freely on vertices, and with finitely many orbits of cubes between any two heights. Then $N$ is finitely presented, and for every $t$ the reduced integral homology of the level at $t$ vanishes in all degrees at least zero.
\end{lemma}

\begin{proof}
This is the Morse theory of Bestvina and Brady \cite{bb}, in the form of \cite[Theorems~2.17 and~2.19]{kropholler}. Enlarge the part of $Y$ over a closed interval to the part over a larger one. When no vertex height is added, the inclusion is a homotopy equivalence. When one is added at an end, ascending or descending links are coned off. By van Kampen and Mayer--Vietoris, the inclusion induces isomorphisms on fundamental groups and integral homology. Every compact set lies over a bounded interval. So the part over any nonempty closed interval, including the level at $t$, is simply connected and has the homology of a point, like $Y$. The level is nonempty: a link with the homology of a point has $H_0\cong\Z$, so every vertex has incoming and outgoing edges. A cube fixed by an element of $N$ has its lowest vertex fixed. Hence $N$ acts freely, with finitely many orbits of cells, on a simply connected complex, and is finitely presented.
\end{proof}

\begin{lemma}\label{lem:count}
Let $V,E,S,C$ be the numbers of vertices, edges, squares and three-cubes of $X$. Then $V+2S<E+3C$.
\end{lemma}

The proof is in Appendix~\ref{app:count}.

Let $Z$ be a component of $X$, with universal cover $\widetilde Z$ and deck group $H$. The orientations define a height function on $\widetilde Z$, unique up to a constant, because opposite edges of a square agree. The group $H$ translates heights by a homomorphism $\varphi\colon H\to\Z$ with kernel $N$. Let $V_Z$ be the number of vertices of $Z$. Every vertex has an outgoing edge by Lemma~\ref{lem:links}(b), so $Z$ contains a directed cycle of length at most $V_Z$. Hence
\begin{equation}\label{eq:period}
  \varphi(H)=h\Z\quad\text{for an integer $h$ with }1\le h\le V_Z .
\end{equation}
Let $c_k(t)$ be the number of $N$-orbits of $k$-cubes that cross the level of $\widetilde Z$ at $t$.

\begin{proposition}\label{prop:level}
For some component $Z$ of $X$ and some integer $t$, the numbers $c_k(t)$ are finite and $c_1(t)-c_2(t)+c_3(t)>1$.
\end{proposition}

\begin{proof}
Summing over components, Lemma~\ref{lem:count} gives a component $Z$ whose numbers of cubes satisfy $V_Z+2S_Z<E_Z+3C_Z$. Let $h$ be as in \eqref{eq:period}. The $N$-orbits of $k$-cubes over a given cube of $Z$ correspond to the heights of its lifts, which form a coset of $h\Z$, and each lift crosses $k$ levels. So $\sum_{t=0}^{h-1}c_k(t)$ is $k$ times the number of $k$-cubes of $Z$, and
\[
  \sum_{t=0}^{h-1}\bigl(c_1(t)-c_2(t)+c_3(t)\bigr)=E_Z-2S_Z+3C_Z>V_Z\ge h .
\]
Some term exceeds one.
\end{proof}

In the next proposition, part (a) uses Theorem~\ref{thm:flat} (Genevois), and parts (b)--(d) use Theorem~\ref{thm:cat} (Cartan--Hadamard and Gromov).

\begin{proposition}\label{prop:groups}
Let $Z$ and $t$ be as in Proposition~\ref{prop:level}, and write $c_k=c_k(t)$.
\begin{enumerate}
\item[\textup{(a)}] The group $H$ is hyperbolic.
\item[\textup{(b)}] The group $N$ is finitely presented.
\item[\textup{(c)}] There is an exact sequence $0\to\Z[N]^{c_3}\to\Z[N]^{c_2}\to\Z[N]^{c_1}\to\Z\to0$ of $\Z[N]$-modules.
\item[\textup{(d)}] The group $H$ is torsion-free.
\end{enumerate}
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:links}(a) and Theorem~\ref{thm:cat}, $\widetilde Z$ has the homology of a point. Its edge graph is connected, as $\widetilde Z$ is, locally finite, as $X$ is finite, and hyperbolic, by Lemma~\ref{lem:rect} and Theorem~\ref{thm:flat}. The group $H$ acts on this graph freely on vertices and with finitely many orbits, which gives (a).

The group $N$ satisfies the hypotheses of Lemma~\ref{lem:morse} by Lemma~\ref{lem:links}(b). This gives (b). The level at $t$ is nonempty, as shown for Lemma~\ref{lem:morse}, and $N$ acts on it freely with $c_k$ orbits of $(k-1)$-cells. Its augmented cellular chain complex is the sequence in (c).

An element of finite order in $H$ lies in $N$. By (c), the finite cyclic group it generates has a free resolution of $\Z$ of finite length, so it is trivial.
\end{proof}

\section{The group}

\begin{lemma}\label{lem:ranks}
Let $K$ be a group with an exact sequence $0\to\Z[K]^{r_2}\to\Z[K]^{r_1}\to\Z[K]^{r_0}\to\Z\to0$.
\begin{enumerate}
\item[\textup{(a)}] If $\cd K\le1$, then $r_0-r_1+r_2\le1$.
\item[\textup{(b)}] If $K$ is finitely generated and is a free product of closed surface groups and free groups, then $r_0-r_1+r_2\le1$.
\end{enumerate}
\end{lemma}

\begin{proof}
If $\Z[K]^p$ maps onto $\Z[K]^q$, then $p\ge q$, by passing to $\Z$ along the augmentation. Let $I$ be the kernel of $\Z[K]^{r_0}\to\Z$.

(a) By Schanuel's lemma $I$ is projective, so $\Z[K]^{r_1}\cong\Z[K]^{r_2}\oplus I$. Also $I\oplus\Z[K]$ maps onto $\Z[K]^{r_0}$. Hence $\Z[K]^{r_1+1}$ maps onto $\Z[K]^{r_2+r_0}$.

(b) Only finitely many factors are nontrivial, and each is finitely generated. The standard presentations of the factors give a presentation of $K$ with $g$ generators and $\ell\le g$ relators. It yields an exact sequence $\Z[K]^{\ell}\to\Z[K]^{g}\to\Z[K]\to\Z\to0$. Let $J$ be the kernel of $\Z[K]^g\to\Z[K]$. By Schanuel's lemma
\[
  J\oplus\Z[K]^{r_1}\oplus\Z[K]\cong\Z[K]^{r_2}\oplus\Z[K]^{g}\oplus\Z[K]^{r_0}.
\]
Since $\Z[K]^\ell$ maps onto $J$, we get $\ell+r_1+1\ge r_2+g+r_0$.
\end{proof}

\begin{lemma}\label{lem:bs}
Let $p,q$ be nonzero integers.
\begin{enumerate}
\item[\textup{(a)}] The element $x$ of $\BS(p,q)$ has infinite order.
\item[\textup{(b)}] If $|p|=|q|$, then $\BS(p,q)$ contains a subgroup isomorphic to $\Z^2$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $x$ act on the rational line as translation by one and $t$ as multiplication by $q/p$.

(b) The elements $x^p$ and $t^2$ commute. If $x^{pi}t^{2j}=1$, then $j=0$ by the homomorphism to $\Z$ with $x\mapsto0$ and $t\mapsto1$, and $i=0$ by (a).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $Z$ and $t$ be as in Proposition~\ref{prop:level}, and put $G=N$. By Proposition~\ref{prop:groups}, $G$ is finitely presented, $\cd G\le2$, and $G$ is a subgroup of the torsion-free hyperbolic group $H$. Since $c_1-c_2+c_3>1$, Lemma~\ref{lem:ranks}(a) gives $\cd G=2$.

Suppose $\BS(p,q)$ embeds in $G$. Since $x\ne1$ and $x^p$ is conjugate to $x^q$, Theorem~\ref{thm:hyp} gives $|p|=|q|$. Then $H$ contains $\Z^2$ by Lemma~\ref{lem:bs}(b), contradicting Theorem~\ref{thm:hyp}.

Suppose $G$ is hyperbolic. By \eqref{eq:period}, $H$ has an element with nonzero image under $\varphi$. With $G$ it generates a subgroup $G\rtimes\Z$ of $H$, which contains no $\Z^2$ by Theorem~\ref{thm:hyp}. By Theorem~\ref{thm:ext}, $G$ has a subgroup $K$ of finite index $d$ that is a free product of closed surface groups and free groups. As $G$ is finitely generated, so is $K$. Restricting the sequence of Proposition~\ref{prop:groups}(c) to $K$ gives one with ranks $dc_3,dc_2,dc_1$, and $d(c_1-c_2+c_3)>1$. This contradicts Lemma~\ref{lem:ranks}(b).
\end{proof}

\section{Comparison with known positive results}\label{sec:known}

By Proposition~\ref{prop:groups}(c), $G$ has Euler characteristic $c_1-c_2+c_3>1$. A finitely generated torsion-free one-relator group has Euler characteristic at most one, by Lyndon's identity theorem \cite[Theorem~2.4.1]{lnb}. So $G$ is not a one-relator group.

Gersten's theorem does not apply to $G$, because $H$ has cohomological dimension three: it acts freely on the contractible three-dimensional complex $\widetilde Z$, and dimension at most two would make $G$ hyperbolic.

The action of $G$ on a level is free and cocompact, but the two-dimensional cells of a level are triangles and hexagons, and we do not know whether a level has a $G$-invariant CAT(0) metric.

\section{Formal verification}\label{sec:formal}

The accompanying Lean package proves Theorem~\ref{thm:main} as \texttt{CdTwo.main}, for $n=2^{65}+1$, from Theorems~\ref{thm:cat}--\ref{thm:ext}. These four are its hypotheses \texttt{CAT0Input}, \texttt{FlatInput}, \texttt{HypInput} and \texttt{ExtInput}, and are not proved in Lean. Beyond them the proof uses only Lean's standard axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.

The file \texttt{Challenge.lean} displays the main theorem, its four hypotheses and the definitions in its conclusion, \texttt{Statements.lean} has one theorem for each lemma and proposition above, or lettered part, and \texttt{LEAN.md} explains the definitions inside the hypotheses. In Lean, a hyperbolic group is one that acts on a connected, locally finite graph satisfying Gromov's four-point condition, with finite vertex stabilizers and finitely many orbits of vertices. That $\cd G=2$ is stated as two conditions: $\Z$ has a finite free resolution of length two over $\Z[G]$, which implies $\cd G\le2$, and it has no projective resolution of length one, so $\cd G>1$.

Lean gives a cube complex by its cubes, colors and faces, and homology by the cellular chain complex. For a connected complex, simple connectivity means that every labeling of edges by a group that is consistent around squares comes from a labeling of vertices.

For Propositions~\ref{prop:level} and~\ref{prop:groups}, Lean takes $H$ to be the group of edge loops at a vertex of $Z$ modulo squares, and $N$ the loops of signed length zero \cite[Propositions~1.26 and~1.39]{hatcher}. The theorem \texttt{deck} proves that this $H$ is the deck group of a connected, simply connected covering of $Z$, with signed length as the change of height.

Lean checks the statements by its own proofs, not the printed text. In five places the arguments differ, and there the printed argument is not machine-checked. For Lemma~\ref{lem:labels}(c), Lean gives every vertex other than a root a parent of smaller rank, instead of cutting a cycle. For Lemma~\ref{lem:links}(b), it cancels the simplices of a link in pairs, ordered by a rank, instead of using joins. For Lemma~\ref{lem:morse}, it pushes chains and extends labelings of edges one height at a time, without homotopy equivalences and without assuming the theorems cited in the printed proof. For Lemma~\ref{lem:count}, it finds the averages by enumerating the bits and uses slightly different bounds for $V$ and $C$. For Proposition~\ref{prop:groups}(d), it computes with the norm element of the group ring of the cyclic group, instead of quoting that a nontrivial finite cyclic group has no finite free resolution of $\Z$.

Three standard facts are not proved in Lean. The definition of a hyperbolic group agrees with the usual one, by the \v{S}varc--Milnor lemma \cite[III.$\Gamma$.2.1 and~I.8.19]{bh}. The definition of simple connectivity agrees with the usual one, because the fundamental group is the group of edge loops modulo squares \cite[Proposition~1.26]{hatcher}. The universal cover is unique up to isomorphism \cite[Proposition~1.37]{hatcher}. Section~\ref{sec:known} is not checked in Lean.

\begin{appendices}

\section{The count of cubes}\label{app:count}

\begin{proof}[Proof of Lemma~\ref{lem:count}]
Put $m=8n$. Call a vertex pure if its three sides agree. There are $2m^3$ pure vertices. The other vertices fall into six side patterns, each with one adjacency condition, and $\Gamma$ has degree at most eight, so $V\le2m^3+48m^2$. No edge joins two pure vertices, and each pure vertex has an outgoing and an incoming edge of each color, so $E\ge12m^3$. Indeed, let all sides be left. As in the proof of Lemma~\ref{lem:links}, the new label must be a neighbor of $z_{i-1}$ in $\Gamma$ with a given third bit and a given first or second bit. If that bit agrees with the one of $z_{i-1}$, use Lemma~\ref{lem:labels}(b). Otherwise use the shift $h_3$. Right labels are similar.

Every square contains exactly one pure vertex, and every three-cube exactly one vertex with all sides left. At a pure vertex the link is a join of three discrete sets. Restore the omitted edges of $\Gamma$. A consecutive pair of labels then gives one direction that keeps the third bit if its first bits agree, and three if they differ. The same holds for directions that change the third bit, with second bits. So the set for this pair has size $4-\alpha_i-\beta_i$, where $\alpha_i=1$ if the first bits agree and $\alpha_i=-1$ if they differ, and $\beta_i$ is defined in the same way from the second bits. Over all pure vertices of one kind, $\alpha_0,\alpha_1,\alpha_2$ have mean zero, are pairwise independent and have product one. The same holds for the $\beta_i$, independently of the $\alpha_i$. The product of two sizes therefore has mean $16$, and that of all three has mean $64-1-1=62$. Restoring edges only adds squares, so $S\le 2m^3\cdot3\cdot16=96m^3$. Omitting them affects at most a fraction $3/n$ of the vertices with all sides left, each of which loses at most $6^3$ three-cubes. Hence $C\ge(62-648/n)m^3$, and
\[
  E-2S+3C\ge\Bigl(6-\frac{1944}{n}\Bigr)m^3>2m^3+48m^2\ge V. \qedhere
\]
\end{proof}

\end{appendices}

\end{document}